\documentclass[11pt,a4paper]{article}
\usepackage[margin=21mm,top=22mm,bottom=22mm,headheight=15pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{courier,mathpazo,amsmath,amssymb,booktabs,array,xcolor,fancyhdr,microtype}
\usepackage[scaled=.91]{helvet}
\usepackage{amsthm,titlesec,mathtools}
\usepackage{hyperref}
\titleformat{\section}{\large\sffamily\bfseries}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries}{\thesubsection}{.7em}{}
\titleformat{\paragraph}[runin]{\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{12pt}{4pt}
\titlespacing*{\subsection}{0pt}{9pt}{3pt}
\titlespacing*{\paragraph}{0pt}{5pt}{6pt}
\newtheorem{theorem}{Theorem}

\allowdisplaybreaks[2]
\definecolor{link}{HTML}{174C70}
\hypersetup{bookmarksdepth=2,colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={The exact value of the complex Grothendieck constant of order two},
 pdfauthor={Erika Bene and Tam\'as V\'ertesi},pdfsubject={Functional analysis and quantum correlations},
 pdfkeywords={Grothendieck inequality, complex spherical harmonics, Bell inequalities, interval arithmetic}}
\numberwithin{equation}{section}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon:#1}}
\newcommand{\doiLink}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\KR}{K_G^{\mathbb R}}
\newcommand{\C}{\mathbb C}
\newcommand{\K}{K_G^{\mathbb C}}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\KG}{K_G^{\C}(2)}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{19}{23}\selectfont\scshape The exact value of the complex\\Grothendieck constant of order two\par}
\vspace{10pt}
{\large Erika Bene and Tam\'as V\'ertesi\par}
\vspace{3pt}
{\small HUN-REN Institute for Nuclear Research, PO Box 51, H-4001 Debrecen, Hungary\par}
\end{center}
\begin{abstract}
We determine the exact value of the complex Grothendieck constant of order two,
$\KG$. It is $1/(2\sqrt{q(1-q)})=1.186562051814953995\ldots$, where $q$
is the unique solution in $(1/2,1)$ of
$\arcsin\sqrt q=(1+2q)\sqrt{q(1-q)}$.
A random pair of phases gives the upper bound. The equality conditions
determine a spherical multiplier on the three-sphere whose norm gives the
matching lower bound. Our proof is analytic up to finitely many explicit
inequalities, which we verify rigorously using interval and integer arithmetic.
No nonzero finite matrix attains the optimal constant. We also obtain
$K_G(4\mapsto2)<\KG<\K(3)$, where $K_G(4\mapsto2)$ is the real constant
for rounding four-dimensional vectors to the plane and $\K(3)$ is the
complex Grothendieck constant of order three.
\end{abstract}
\noindent{\small\textbf{Keywords.} Grothendieck inequality, complex Grothendieck constant, spherical harmonics, phase rounding, Bell inequalities.\\
\textbf{2020 Mathematics Subject Classification.} Primary 46B28. Secondary 33C55, 65G30, 81P40.}

\section{Introduction}

How much can the maximum of a bilinear form increase when its scalar
variables are replaced by unit vectors? Grothendieck's inequality
\cite{Groth,Pisier} bounds this increase by a universal factor, independent
of both the size of the coefficient matrix and the dimension of the vectors.
For complex coefficients the scalar variables are phases. The first
nontrivial order allows two complex coordinates.

Two questions arise even in this case. What is the smallest factor valid
for every finite matrix? Can a single matrix realize that factor?
Grothendieck's inequality ensures that a finite least upper bound exists.
Attainment is a separate issue because the matrix dimensions are
unrestricted. In the real order-two problem a $2\times2$ matrix attains
the sharp bound. In the complex order-two problem we determine the
sharp bound and show that every nonzero finite matrix falls strictly
below it.

\subsection{Constants and conventions}
For $\mathbb F=\R$ or $\C$ let $S(\mathbb F^d)$ be the unit sphere.
For $M\in\mathbb F^{m\times n}$ define
\begin{equation}\label{eq:def}
 Q_d^{\mathbb F}(M)=\max_{x_i,y_j\in S(\mathbb F^d)}
 \Rea\sum_{i=1}^m\sum_{j=1}^n M_{ij}\ip{x_i}{y_j},
 \qquad
 K_G^{\mathbb F}(d)=\sup_{M\ne0}\frac{Q_d^{\mathbb F}(M)}{Q_1^{\mathbb F}(M)} .
\end{equation}
The inner product is linear in its first argument. The supremum ranges
over all finite rectangular matrices over the indicated field.
Multiplying all $x_i$ by one scalar of modulus one shows that taking
the absolute value of the sum gives the same maximum. In order one the
variables are signs over $\R$ and phases over $\C$. Independent random
signs give mean square $\sum_{ij}|M_{ij}|^2$ for the absolute value of
the sum, so the denominator is positive. We abbreviate $Q_d^{\C}$ to $Q_d$.
The sequence $K_G^{\mathbb F}(d)$ is nondecreasing and its limit
is the unrestricted constant $K_G^{\mathbb F}$.

The order refers to the dimension of the vectors. For example, for
complex matrices of size $2\times2$ even unrestricted vectors give a
ratio of one \cite{Pisier,Davie,Tonge}. For each fixed matrix shape
the normalization $Q_1(M)=1$ defines a compact set, by continuity and
the mean square estimate above. The continuous function $Q_2$ therefore
has a maximum on this set. By Theorem~\ref{thm}, any sequence approaching
$\KG$ must consequently have unbounded matrix size.

By definition $\KR(1)=\K(1)=1$, with equality for every nonzero matrix.
In order two, $\KR(2)=\sqrt2$ \cite{Krivine,CHSH}, whereas
$\KG=1/(2\sqrt{q(1-q)})$ with $q$ as in Theorem~\ref{thm}.
To our knowledge, the exact values at higher orders remain open
over both fields.

\subsection{Historical background}
Grothendieck's tensor product theorem \cite{Groth} entered Banach space
theory in its modern form through the work of Lindenstrauss and
Pe\l czy\'nski \cite{LP}. Pisier \cite{Pisier} surveys its many equivalent
formulations. The matrix inequality and its variants with a rank constraint
also underlie approximation algorithms \cite{Alon,BOV,FRZ}.
In the real case Krivine \cite{Krivine} used functions of positive type
on spheres to prove the upper bound $\KR(2)\le\sqrt2$. The matching
lower bound is witnessed by the CHSH matrix \cite{CHSH}
\[
 M=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 Q_1^\R(M)=2,\qquad Q_2^\R(M)=2\sqrt2.
\]
Indeed, optimizing over the two row vectors gives
$\norm{y_1+y_2}+\norm{y_1-y_2}$, maximal at orthogonal column vectors.

For the unrestricted real problem Braverman, Makarychev, Makarychev
and Naor \cite{BMMN} improved Krivine's upper bound. Two approaches
to lower bounds are particularly relevant here. Finite Bell inequalities
give explicit matrices, as in the work of Fishburn and Reeds
\cite{Fishburn}. In the continuous setting Davie \cite{Davie84} and
Reeds \cite{Reeds91} independently obtained the lower bound
$1.6769\ldots$ by subtracting a multiple of the identity from a projection
onto linear functions. Davie worked on spheres of increasing dimension
and Reeds used Gaussian space. Recent improvements use higher Hermite
projections \cite{Jones,HJMreal}. For finite orders, recent work
includes optimization over finite matrices \cite{Marton,DVP} and
spherical kernels \cite{BVfirst,Marseille,Pokutta,BV}. In particular,
two Hexagon preprints treat the inequality $\KR(4)>3/2$
\cite{Marseille} and the exact threshold for hemispherical strategies
in the real cubic family \cite{BV}.

For complex scalars, Pisier \cite{Pisier78} obtained the unrestricted
upper bound $e^{1-\gamma}$, where $\gamma$ is Euler's constant.
Haagerup \cite{Haagerup} improved it to approximately $1.40491$.
Davie's construction \cite{Davie84} also gave the long-standing complex
lower bound $1.33807\ldots$. K\"onig \cite{Koenig} refined the analysis
in finite dimension. Section~\ref{sec:earlier} compares the resulting
estimates with our order-two value.

Tao et al.'s GitHub project \cite{Tao} lists the unrestricted real and
complex problems as 10a and 10b, respectively. For background see
also \cite{Wiki}. Guo, Fang and Lu \cite{GFL} raised the complex lower
bound above $1.3558$. Heilman, Jones and Malavolta \cite{HJM,HJMcode}
report $1.4<\K<1.40490$. Further Gaussian rounding constructions
appear in the record for problem 10b \cite{Du,Tir,Wright}.

Uyar \cite{Uyar,Uyarcode} reports a Lean proof of $\K\le1.40457$.
Galatan \cite[Theorem~1.1]{Galatan} combines six Gaussian rounding
schemes in a Lean~4 proof of $\K\le1.40456$. Both bounds lie strictly
below the candidate value of approximately $1.404576$ suggested by
Haagerup \cite[p.~202]{Haagerup}. Uyar also reports separate exact
arithmetic certificates for $1.40095<\K<1.404502384$.
These recent, unrefereed estimates concern the unrestricted constant.
The proofs below are independent of them.

\subsection{Real dimension ratios and quantum correlations}
Following Designolle, V\'ertesi and Pokutta \cite{DVP}, write
\begin{equation}\label{eq:arrow}
 K_G(b\mapsto a)=\sup_{0\ne M\ \mathrm{real}}
 \frac{Q_b^\R(M)}{Q_a^\R(M)}\qquad(1\le a\le b).
\end{equation}
The arrow indicates the direction of rounding, from dimension $b$ to
dimension $a$. Thus $K_G(b\mapsto1)=\KR(b)$. Realification is an
isometry from $\C^d$ onto $\R^{2d}$ for the real part of the inner
product. For every real $M$ it gives $Q_d(M)=Q_{2d}^\R(M)$. Hence
\begin{equation}\label{eq:restriction}
 K_G(2d\mapsto2)=\sup_{0\ne M\ \mathrm{real}}\frac{Q_d(M)}{Q_1(M)}
 \le \K(d).
\end{equation}
Allowing complex coefficients enlarges the class of matrices in the
supremum. Theorem~\ref{thm:ratios} shows that the inequality is strict
for $d=2$.

Bell correlations give a physical interpretation of \eqref{eq:arrow}
\cite{CHSH,Bell,Ts80,Ts87,Brunner}. Real vector inner products are
realizable as correlations of binary observables on an entangled state.
For example, let $X,Y,Z$ denote the Pauli matrices. In four dimensions
take $\Gamma=(X\otimes I,Z\otimes I,Y\otimes X,Y\otimes Z)$.
These Hermitian matrices anticommute in pairs and square to $I$.
For unit $u,v\in\R^4$ the observables $u\cdot\Gamma$ and
$(v\cdot\Gamma)^\top$ on the two halves of
$|\Phi_4\rangle=\tfrac12\sum_{k=1}^4|k,k\rangle$ have correlation
$\tfrac14\operatorname{tr}((u\cdot\Gamma)(v\cdot\Gamma))=u\cdot v$.

The analogous realization of planar correlations uses $(X,Z)$ and
$|\Phi_2\rangle=(|0,0\rangle+|1,1\rangle)/\sqrt2$. Thus
$K_G(4\mapsto2)$ compares the optima of a correlation Bell functional
over two restricted vector models, one of which already allows
planar measurements. For the relation to dimension witnesses
see \cite{DVP,VP,BBT,DBV}.

With signs in the denominator, $K_G(3\mapsto1)=\KR(3)$ determines
the critical visibility $\eta_{\rm crit}=1/\KR(3)$ for the two-qubit
Werner state under projective measurements
\cite{Werner,Acin,Vertesi,Hirsch,Designolle,PDQ}. In particular,
Porto, Designolle and Quintino \cite[Sec.~3.3, Eq.~(12)]{PDQ} certify
a local hidden-variable model for all projective measurements up to
a rational visibility $\eta_0\simeq0.691063020608$.
Thus $\KR(3)\le1/\eta_0<1.44705$. Pokutta \cite{Pokutta} reports
a tighter interval for $\KR(3)$.

\section{Main results}\label{sec:main}
The sharp factor in $Q_2(M)\le KQ_1(M)$ for complex matrices $M$
is determined by a single scalar equation.

\begin{theorem}\label{thm}
Let $q$ be the unique root in $(1/2,1)$ of
\begin{equation}
 \arcsin\sqrt q=(1+2q)\sqrt{q(1-q)}. \label{eq:root}
\end{equation}
Then
\begin{equation}\label{eq:answer}
 \boxed{\displaystyle \KG=\frac1B,\qquad B=2\sqrt{q(1-q)}.}
\end{equation}
In particular,
\[
 1.18656205181495399507<\KG<1.18656205181495399508.
\]
Every nonzero finite complex matrix satisfies $Q_2(M)<Q_1(M)/B$.
\end{theorem}

A single rounding rule gives both the upper bound and nonattainment.
The main difficulty is to construct matrices whose ratios approach $1/B$.
The next theorem quantifies what changes when the coefficients are
real or a third complex coordinate is allowed.

\begin{theorem}\label{thm:ratios}
With $B$ as in Theorem~\ref{thm}, the following bounds hold.
\begin{align}
 1.152594031 &<K_G(4\mapsto2)\le\frac1{B+2\cdot10^{-6}}
                 <1.18655924<\KG,\label{eq:compfour}\\
 \KG &<1.210773642<K_G(6\mapsto2)\le\K(3).\label{eq:compsix}
\end{align}
\end{theorem}

\subsection{Comparison with earlier estimates}\label{sec:earlier}
K\"onig's finite-dimensional estimates \cite{Pisier,Koenig} and the
values collected by Finch \cite[\S3.11]{Finch} and Weisstein
\cite{Weisstein} place $\K(2)$ between approximately $1.1526$ and
$1.2157$. The corresponding endpoints for $\K(3)$ are approximately
$1.2108$ and $1.2744$. These rounded ranges overlap.
The upper bound in Theorem~\ref{thm} falls below the
historical lower estimate for order three. To avoid any dependence on
rounded values, Section~\ref{sec:shift} proves
$1.210773642<K_G(6\mapsto2)\le\K(3)$ by rational inequalities.
Together with the rounding of Section~\ref{sec:round}, this separates
the two complex orders without using the lower bound on $\KG$.

For $K_G(4\mapsto2)$ the projection bound of \cite{VP,BBT} gives
$9/8$, as recorded in Eq.~(11) and Table~III of \cite{DVP}.
Table~IV of \cite{DVP} gives the larger numerical estimates $1.1704$
and $1.1741$ from the 600-cell and 120-cell, respectively, with
heuristic planar optimization. The lower bound in \eqref{eq:compfour}
improves the certified value $9/8$ and leaves both numerical candidates
possible. The exact complex constant itself supplies an upper bound
through \eqref{eq:restriction}. The strict improvement in
\eqref{eq:compfour} uses additional orthogonal symmetry. The upper
bound in Eq.~(19) of \cite{DVP} concerns $K_G(3\mapsto2)$.

\pagebreak[2]
\subsection{Ideas of the proof}
\paragraph{Rounding and its equality conditions.}
Project both vectors onto the same random complex line. Rotate the two
resulting phases in opposite directions by angles depending on the
lengths of the projections. Averaging the two assignments cancels the
nonlinear terms, leaving a multiple of the original inner product.
Maximizing this multiple over one parameter gives \eqref{eq:root}.
A related use of opposite rotations occurs in Ye's reduction from
six real dimensions to four \cite{Ye}. If a finite matrix attained the
bound, almost every pole would give optimal phases. Moving the pole
through a zero of a single projection then forces the corresponding
row to contribute zero.

\paragraph{A matching operator.}
The equality conditions also suggest how to construct a matching
lower bound. Following the spherical approach of \cite{Krivine,Koenig}
and the use of primal and dual bounds in \cite{HJMreal,HJM},
we seek a self-adjoint operator on $S^3\subset\C^2$ that fixes the
two coordinates and sends either optimal phase to a positive multiple
of the other. This forces a quotient of Jacobi coefficients at every
odd degree in the common-phase subspace. The quotients decay
quadratically, so the infinite tail can be estimated analytically.

\paragraph{The scalar optimum.}
After alignment of the linear part, two radial directions explain
equality. Two angular modes obstruct a direct quadratic bound with
a fixed weight. Their coefficients are retained while the other
moments are eliminated by quadratic minimization. A weight for the
two pointwise disk constraints can then be chosen as a function of
five real variables. Away from equality a finite family of weights
suffices. Near equality, interpolation of inverse Gram matrices and
positivity of Bernstein coefficients \cite{Lorentz} control even
perturbations for which the margin tends to zero.

\paragraph{Separating the real and complex problems.}
Orthogonal averaging for a real matrix acts on the entire space of
harmonics of a given degree. Two angular frequencies absent from the
complex multiplier become available. They give a perturbation
that improves any nearly sharp planar rounding. The lower bounds
for $K_G(2d\mapsto2)$ combine the shifted projection of Davie and
Reeds \cite{Davie84,Reeds91} with the concavity argument for projected
lengths in \cite{BBT}.

\section{Open problems}
\begin{enumerate}
\item What is the exact value of $K_G(4\mapsto2)$? Can a finite matrix
attain it? In particular, can one certify the polytope estimates
of \cite{DVP} or exhibit a larger ratio?
\item Can $\KR(3)$ be evaluated analytically? Its reciprocal is the
critical visibility for projective measurements on two-qubit Werner
states \cite{DVP,Acin,Hirsch,PDQ}. Pokutta \cite{Pokutta} reports
$1.44434386<\KR(3)<1.44521524$.
Can a rounding rule be found whose
equality conditions determine a bounded multiplier?
\item What is $\K(3)$? More generally, for which $d\ge3$ is the
restriction in \eqref{eq:restriction} strict? Can one separate
consecutive complex orders in every dimension?
\item How rapidly can the quotient for finite matrices approach
\eqref{eq:answer} as the number of rows and columns grows?
Can a single analytic family of weights replace the finite subdivision
in the proof of Theorem~\ref{thm}?
\end{enumerate}

\section{Organisation of the proof}
Section~\ref{sec:round} gives the rounding and its equality equations.
Sections~\ref{sec:operator} and \ref{sec:tail} construct the multiplier
and control the infinite tail. Sections~\ref{sec:params}--\ref{sec:weights}
reduce the scalar norm bound to five variables.
Sections~\ref{sec:global} and \ref{sec:local} prove the required
inequalities away from and near equality. Section~\ref{sec:conclude}
passes to finite matrices, describes equality on the sphere and proves
nonattainment. Sections~\ref{sec:strictreal} and \ref{sec:shift}
prove Theorem~\ref{thm:ratios}. Appendix~\ref{sec:verification}
gives the arithmetic details for independent verification.

\section{Proofs}\label{sec:proof}
All sphere measures are normalized. We use $\ip{f}{g}=\E(f\bar g)$
in $L^2$ and $z^*Dz$ for the quadratic form of a Hermitian matrix $D$
on a column $z$. All terminating decimals in inequalities denote
rationals.

\subsection{The upper bound and the equality equations}\label{sec:round}
The rounding uses two real functions whose squares sum to one.
For $q$ from \eqref{eq:root}, write $c=\sqrt q$ and set
\[
 a(x)=cx,\qquad b(x)=\sqrt{1-qx^2},\qquad L(x)=a(x)/b(x),\quad
 H_0=(a+b)/\sqrt2,\quad H_1=(a-b)/\sqrt2.
\]
Here $0\le x\le1$ and the radial probability measure is $2x\dd x$.
For a uniform pole $w\in S(\C^2)$ put $z=\ip{u}{w}$ and $x=|z|$ for a fixed unit vector $u$.
The law of $x^2$ is uniform, since for two independent standard complex
Gaussians the squared moduli are independent exponentials and the first
divided by their sum is uniform. Use the phases
\[
 \frac{z}{|z|}\big(H_0(x)\pm\ii H_1(x)\big)
\]
on opposite sides and interchange them with probability $1/2$. Values at zero
are immaterial. Write $A_w(u)=cz$ and $D_w(u)=\operatorname{phase}(z)b(x)$.
The identity $H_0^2+H_1^2=1$ gives unit modulus. Averaging over the
interchange for fixed $w$ gives
\[
 A_w(u)\overline{D_w(v)}+D_w(u)\overline{A_w(v)} .
\]
Since $A_w(u)$ is linear in $u$,
averaging over rotations fixing $v$ replaces $u$ in the first
cross product by $\ip uv v$. Its expectation is $\ip uv\E(ab)$.
The second term gives the same value by interchanging $u,v$ and
conjugating. Thus the mean correlation for $u,v$ is $B\ip{u}{v}$, where
\begin{equation}
 B=2\E(ab)=\frac{\arcsin\sqrt q-(1-2q)\sqrt{q(1-q)}}{2q}
 =2\sqrt{q(1-q)}. \label{eq:B}
\end{equation}
This proves $\KG\le 1/B$. The left side of \eqref{eq:root} minus its right side
has derivative $q(4q-2)/\sqrt{q(1-q)}$, and has opposite signs at $1/2$ and $1$.
In fact, writing $B(q)$ for the middle expression in \eqref{eq:B},
we have $2q^2 B'(q)=(1+2q)\sqrt{q(1-q)}-\arcsin\sqrt q$, so this
root maximizes the mean correlation factor.
Differentiating $2\E(ab)$ in $q$ gives zero at the root. Consequently
\begin{equation}
 \E(a^3/b)=\E(ab),\qquad \E L=B,\qquad
 \rho_t^2:=\E(LH_t^2)=\frac{B+(-1)^t q}{2}\quad(t=0,1).
 \label{eq:rho}
\end{equation}

\lead{Design of the operator}
A matrix has a useful continuous analogue. For a bounded
operator $T$ on $L^2(S^3)$ its scalar optimum is
\[
 \sup_{|f|,|g|\le1}\Rea\ip{Tf}g
 =\sup_{|f|\le1}\E|Tf|=\norm{T}_{L^\infty\to L^1},
\]
since one can take $g$ to be the phase of $Tf$. A pair of
unit-vector fields has score $\Rea\sum_\ell\ip{Tf_\ell}{g_\ell}$.
If $T$ fixes both coordinates, the identity field paired with itself
scores one. We therefore seek a scalar optimum of $B$.

Suppose a bounded self-adjoint operator $T$ on $L^2(S^3)$
commutes with $U(2)$ and fixes the coordinates. Suppress the
common factor $\ee^{\ii\alpha}=\operatorname{phase}(u_1)$ in radial functions.
If its $L^\infty\to L^1$ norm is at most $B$, the phases
$F_\pm=H_0\pm\ii H_1=\ee^{\mp\ii\pi/4}(b\pm\ii a)$
must attain that norm as a pair. Indeed,
$\Rea\ip{TF_+}{F_-}=2\Rea\ip{Ta}b=B$ by self-adjointness.
Pointwise maximization over the disk gives $TF_\pm=\lambda_\pm F_\mp$
almost everywhere for nonnegative functions $\lambda_\pm$.
Thus $Tb\pm\ii a=\lambda_\pm(a\pm\ii b)$.
Taking real parts gives $\lambda_+=\lambda_-$ since $a>0$ almost
everywhere. Subtraction gives $\lambda_\pm=L$. Thus the necessary equations are
\begin{equation}
 Ta=a,\qquad Tb=a^2/b.
 \label{eq:force}
\end{equation}
These equations give $TH_0=LH_0$ and $TH_1=-LH_1$. Hence $T$ maps each rounding
phase to $L$ times the other. The pair scores $\E L=B$. The main issue is ruling out
\emph{all} better pairs, including functions depending on both coordinates.
A weighted quadratic estimate will rule out all such pairs.
The choice of weight depends on just five real parameters.

\subsection{A multiplier on the three-sphere}\label{sec:operator}
Parametrize $S(\C^2)$ by $(x\ee^{\ii\alpha},\sqrt{1-x^2}\ee^{\ii\beta})$.
The angles are independent uniform, and $y=x^2$ is uniform on $[0,1]$.
Set $\theta=\alpha-\beta$. The subspace transforming by $\ee^{\ii\lambda}$
under a common rotation through $\lambda$ consists of
$\ee^{\ii\alpha}F(x,\theta)$. Its orthogonal projection is averaging against
$\ee^{-\ii\lambda}$ along these rotations. In particular it preserves the unit
disk constraint almost everywhere. The operator $T$ is set to zero on the orthogonal complement.

Within this subspace use the following orthonormal basis, suppressing $\ee^{\ii\alpha}$.
For $m\in\mathbb Z$ set $r=|m+1|$, $s=|m|$, $j_0=(r+s-1)/2$ and $i=j-j_0\ge0$. Put
\begin{align}
 p_{jm}(x)&=x^r(1-x^2)^{s/2} R_i(x^2), \nonumber\\
 R_i(y)&=\sqrt{\frac{(2i+r+s+1)i!(i+r+s)!}{(i+r)!(i+s)!}}\,
 P_i^{(s,r)}(2y-1).
 \label{eq:jac}
\end{align}
The basis elements are $p_{jm}(x)\ee^{\ii m\theta}$. Orthogonality follows
from the Jacobi weight $y^r(1-y)^s$ and completeness from Fourier expansion
and polynomial density \cite{Szego,DaiXu}. More explicitly, Rodrigues'
formula here is
\[
 P_i^{(s,r)}(2y-1)=\frac{(-1)^i}{i!y^r(1-y)^s}
 \frac{\dd^i}{\dd y^i}\big[y^{i+r}(1-y)^{i+s}\big].
\]
Integrating by parts $i$ times gives orthogonality to lower powers,
and pairing with the leading term $\binom{2i+r+s}i y^i$ gives
the reciprocal square of the prefactor in \eqref{eq:jac}.
 With the common phase restored the angular frequencies
are $(m+1,-m)$. For clarity, the metric is
$\dd x^2/(1-x^2)+x^2\dd\alpha^2+(1-x^2)\dd\beta^2$
and the spherical Laplacian in these coordinates is
\[
 \Delta=\frac1x\partial_x\!\left(x(1-x^2)\partial_x\right)
       +\frac{\partial_\alpha^2}{x^2}+\frac{\partial_\beta^2}{1-x^2}.
\]
Substitution of the Jacobi differential equation gives eigenvalue
$-(2j+1)(2j+3)$. Therefore each fixed-$j$ subspace is invariant under $U(2)$,
which preserves the metric and commutes with the common rotations.
In particular $j=0$ corresponds to the two coordinates.

Let $T$ act by $d_j$ on this entire subspace, where
\begin{equation}
 d_j=\frac{\E(p_{j0}a^2/b)}{\E(p_{j0}b)}. \label{eq:mult}
\end{equation}
Equation \eqref{eq:rho} gives $d_0=1$, and the radial expansion gives
\eqref{eq:force}. The denominator and boundedness are checked below.
The first multipliers, rounded for orientation, are
\[
 1,\quad -0.715590916,\quad 0.271185685,\quad -0.185079585,\quad
 0.041460941,\quad -0.043216238.
\]
Thus the equality equations lead beyond the linear and cubic projections.
In particular, the multiplier below is not a finite polynomial in the
correlation. We need uniform bounds even for very large degrees.

\begin{lemma}\label{lem:mult}
The denominators in \eqref{eq:mult} are nonzero. We have
\begin{align*}
 |d_j|&<.716 &&(j\ge1),\\
 |d_j|&<.044,\qquad (2j+2)^2 |d_j|<6.25 &&(j\ge4),\\
 d_j&<0 &&(j\ge5),\\
 -.61&<(j+1)^2 d_j<0 &&(j\ge10).
\end{align*}
\end{lemma}
\begin{proof}
For each fixed index the integrals can be evaluated by a recurrence. Put
$J_j(y)=P_j^{(0,1)}(2y-1)=\sum_l p_l y^l$ and
$I_k=(1-q)^{-1/2}\int_0^1 x^{2k}/b(x)\dd x$.
Equation \eqref{eq:root} and integration by parts give
\[
 I_0=1+2q,\qquad I_k=\frac{(2k-1)I_{k-1}-1}{2kq}.
\]
Thus every multiplier is a rational function of the single number $q$,
\begin{equation}
 d_j=\frac{q\sum_l p_l I_{l+2}}{\sum_l p_l(I_{l+1}-q I_{l+2})}.
 \label{eq:rational}
\end{equation}
This follows by cancelling the common factors in \eqref{eq:mult}. For
$1\le j\le60$, direct substitution verifies the stated inequalities and the
denominator sign $(-1)^j$. The polynomial coefficients and details of
the finite checks are given in \S\ref{sec:verification}.

For the uniform estimate assume $j\ge61$, put $N=j+1$ and define
$C_k=\int_0^1 y^{k+1/2}J_j(y)\dd y$. Rodrigues' formula and integration by parts
give
\[
 C_k=\frac{\prod_{i=0}^{j-1}(k-1/2-i)}{j!}
       \int_0^1 y^{k+1/2}(1-y)^j\dd y,\qquad
 C_0=\frac{2(-1)^j}{(2j+1)(2j+3)} .
\]
In particular $u_k=q^k C_k/C_0$ satisfies
\[
 u_0=1,\quad \frac{u_k}{u_{k-1}}=
 \frac{q(k^2-1/4)}{(k+1/2)^2-N^2}.
\]
With $z_k=4^{-k}\binom{2k}{k}$, the binomial series give
\begin{equation}
 d_j=\frac{\sum_{k\ge1} z_{k-1}u_k}
 {1-\sum_{k\ge1}z_ku_k/(2k-1)} .
 \label{eq:series}
\end{equation}
Both expansions converge uniformly in $y$, since $.769<q<.77$.
To estimate the tail, observe that for $k\ge j$ the
prefactor in Rodrigues' formula is between zero and $\binom{k}{j}$. Hence
\begin{align*}
 \sum_{k\ge j} q^k |C_k|
 &\le \int_0^1 \frac{\sqrt y}{1-qy}
       \left(\frac{qy(1-y)}{1-qy}\right)^j\dd y
 \le \frac{(.36)^j}{.23}.
\end{align*}
Indeed the maximum of the fraction in parentheses is
$(1-\sqrt{1-q})/(1+\sqrt{1-q})<.36$. Consequently
$N^2\sum_{k\ge j}|u_k|\le 2N^4(.36)^j/.23$.

Put $h=\lfloor j/2\rfloor$. We have $.576<N^2|u_1|<.579$, $u_1<0$.
The ratio of absolute values is below $.00076$ at $k=2$, and below
$.26$ up to $k=h$, since $k+1/2\le N/2$. For $h\le k\le j$,
$|u_k|\le\max(|u_h|,|u_j|)$ by the increasing absolute ratios up to $j$.
Combining these bounds gives
\[
 N^2\sum_{k\ge2}|u_k|
 \le\frac{.579\cdot.00076}{1-.26}
     +j\cdot.579(.26)^{h-1}
     +(j+1)\frac{2N^4(.36)^j}{.23}<.001 .
\]
For the last inequality one may use $h\ge(j-1)/2$ and evaluate the
decreasing terms at $j=61$. The denominator in \eqref{eq:series}
differs from one by less than $.580/N^2$. The numerator is negative
and has absolute value below $.580/N^2$. This proves all four bounds.
\end{proof}

\subsection{Controlling the infinite tail}\label{sec:tail}
All Fourier factors in this section include the common phase. The following
estimates also control the singular reciprocal of $L$ at $x=0$.

\begin{lemma}\label{lem:tail}
Put $\eta=1/4$ and $\delta=.61(3+4\cdot62)/(c\cdot62^2)<.046$.
For any $F$ in $L^2$ of the sphere,
\[
 \sum_{j>60,m}|d_j|\,|\widehat F_{jm}|^2\le\delta\E L|F|^2.
\]
If we sum instead over $m\notin\{-4,-3,\ldots,3\}$ and all allowed $j$,
the same bound holds with $\eta$ in place of $\delta$.
\end{lemma}
\begin{proof}
For either index set, take a finite combination $g$ of its orthonormal basis
functions with coefficients $\sqrt{|d_j|}\,z_{jm}$, $\sum|z_{jm}|^2=1$.
By duality and weighted Cauchy--Schwarz it suffices to bound $\E(|g|^2/L)$.
Integration by parts using $(x(1-x^2))'=1-3x^2$ gives
\[
 \E(|g|^2/x)
 \le 3\norm{g}_2^2+2\norm{g}_2\norm{\nabla g}_2 .
\]
Indeed the derivative term is bounded by
$4\int x(1-x^2)|g||\partial_xg|\dd x$ averaged in the angles.
For $j>60$, $\norm{g}_2^2\le.61/62^2$ and $\norm{\nabla g}_2^2\le4\cdot.61$
by the Laplace eigenvalues. Now use $1/L\le1/(cx)$.

For the other index set, $j\ge4$ and the $\alpha$-frequency has absolute
value at least four. Thus $\norm{g/x}_2\le\norm{\nabla g}_2/4$ by the
angular part of the metric, and
\[
 \E(|g|^2/L)\le\frac{\norm{g}_2\norm{\nabla g}_2}{4c}
 \le\frac{\sqrt{.044\cdot6.25}}{4c}<.150<\eta.
\]
\end{proof}

\subsection{Reduction to five real variables}\label{sec:params}
Let $f,g$ be any two disk-valued functions. Project both to the common-phase
subspace as in \S\ref{sec:operator}, then suppress $\ee^{\ii\alpha}$.
Write $h=(f+g)/2$, $k=(f-g)/2$. The score is
\begin{equation}
 \mathcal S=\Rea\ip{Tf}{g}=\ip{Th}{h}-\ip{Tk}{k}.
 \label{eq:score}
\end{equation}
Let $\sigma$ be an independent uniform sign and write $X=h+\sigma k$. Thus
$|X|\le1$. Use the probability measure
\[
 \dd\nu=\frac L B\,2x\dd x\,\frac{\dd\theta}{2\pi}\,\dd\Pr(\sigma),\qquad
 \norm X_\nu^2=\frac1B\E L(|h|^2+|k|^2).
\]
Hereafter $P$ denotes projection to $j=0$. Choose the pole by a unitary
change so that $Ph$ is along the first coordinate, giving $\widehat h_{0,-1}=0$.
Define the four complex numbers
\begin{align}
 A&=\frac{\E LH_0h}{\sqrt B\,\rho_0},&
 D&=\frac{\E LH_1 k}{\sqrt B\,\rho_1},&
 U&=\frac{\widehat k_{1,-1}}{\sqrt B},&
 V&=\frac{\widehat k_{1,-2}}{\sqrt B} .
 \label{eq:moments}
\end{align}
The hats denote unweighted coefficients in \eqref{eq:jac}.
We will use
\[
 R=D/A,\qquad u=U/A,\qquad v=V/A.
\]

\lead{The range needed in the proof}
If $\mathcal S>B$, Lemma~\ref{lem:mult} and $\norm h_2^2+\norm k_2^2\le1$ imply
\[
 B<\gamma+(1-\gamma)\norm{Ph}_2^2,\quad \gamma=.716,
 \qquad \norm{Ph}_2>.668,\quad
 \norm{(I-P)h}_2^2+\norm k_2^2<.745^2 .
\]
Let $m_h=\norm{(I-P)h}_2$, $\ell=\norm k_2$. Write
$a_t=(c+(-1)^t B/c)/2$ for the coefficient of $H_t$ along $\sqrt2 x$ and
$b_t^2=(1+(-1)^t B)/2-a_t^2$ for the remaining squared norm.
Using $LH_t=(-1)^t TH_t$ and the pole alignment gives
\[
 |A|\ge\frac{.668\,a_0-\gamma b_0 m_h}{\sqrt B\,\rho_0}
 > 1.115\cdot.668-.241m_h>0 .
\]
The three functionals $D,U,V$ act on mutually orthogonal modes of $k$.
Their norms are at most $\sqrt{a_1^2+\gamma^2 b_1^2}/(\sqrt B\,\rho_1)$,
$1/\sqrt B$ and $1/\sqrt B$, respectively, all below $1.16$. Thus
$(|D|^2+|U|^2+|V|^2)^{1/2}\le1.16\ell$. Cauchy--Schwarz gives
\[
 1.16\ell+1.2\cdot.241m_h
 \le .745\sqrt{1.16^2+(1.2\cdot.241)^2}<1.2\cdot1.115\cdot.668 .
\]
In particular $|R|^2+|u|^2+|v|^2<1.2^2$.

A common phase makes $A>0$. Translation of $\theta$ then makes $U$ real and
nonnegative, with arbitrary translation allowed when $U=0$. Conjugating both
functions and reversing $\theta$ sends $(R,u,v)$ to
$(\overline R,u,\overline v)$. Swapping $f,g$ and translating $\theta$
by $\pi$ sends it to $(-R,u,-v)$. Each operation preserves \eqref{eq:score}. Hence it suffices to check
\begin{equation}
 z=(\Rea R,\Ima R,u,\Rea v,\Ima v)\ \in\
 \mathcal B=[0,1.2]^3\times[-1.2,1.2]^2 .
 \label{eq:box}
\end{equation}

\subsection{A finite quadratic majorant}\label{sec:majorant}
The next construction preserves both equality directions exactly. It gives a
column $\Phi$ of 44 orthonormal functions in $L^2(\nu)$, and a real symmetric
matrix $D_*$ with the following property. Put
$w_i=\int\overline{\Phi_i}X\dd\nu$. Then
\begin{equation}
 \frac{\mathcal S}{B}
 \le\eta\norm X_\nu^2+(1-\eta)\, w^*D_* w .
 \label{eq:major}
\end{equation}
The following steps specify every entry of the majorant.

\lead{Blocks}
Write $t=0$ for $h$ and $t=1$ for $k$. Each block $(m,t)$ corresponds to the
factor $\ee^{\ii m\theta}\sigma^t$. Outside $-4\le m\le3$,
Lemma~\ref{lem:tail} already gives the first term in \eqref{eq:major}.
Within a block use the radial Hilbert space with inner product weighted by
$L\,2x\dd x$, temporarily without the factor $1/B$. Let $F$ denote the radial
coefficient of $X$ in this block. In block $m=0$ first split off the unit
vector $H_t/\rho_t$. Its contribution to the signed score is exactly the
squared weighted norm of that component, and the cross term vanishes by
\eqref{eq:force}. Thus this direction gets eigenvalue one in $D_*$.
Continue on its weighted orthogonal complement. In other blocks use the
whole radial space. Denote the residual function by $F'$.

Write $p_j=p_{jm}$, $s_j=(-1)^t d_j$. The linear functionals
$F'\mapsto \int p_j F'\,2x\dd x$ are represented in this weighted space by
\[
 b_j=p_j/L\quad(m\ne0),\qquad
 b_j=p_j/L-v_jH_t/\rho_t\quad(m=0),\qquad
 v_j=\E(p_j H_t)/\rho_t .
\]
These functions belong to the weighted space by integrability of $1/L$.
Let $J^0$ be their Gram matrix, with indices $j=j_0,\ldots,60$. Thus
$J^0_{ij}=\E(p_i p_j/L)-\mathbf 1_{m=0}v_i v_j$.

\lead{Splitting the degrees}
The low set $I$ is $j_0,\ldots,3$, except that it extends to $5$ in
$(m,t)=(-1,1)$. Denote the column of its moments by $a_I$.
For $t=0$ retain only $j=4$ as the additional set $J$ and discard the
nonpositive terms $j\ge5$. For $t=1$ the additional set $J$ contains
every index after $I$ through 60. The variables $J$ and $J^0$ denote an
index set and a matrix, respectively.

When $t=1$ the omitted tail contributes at most
$\delta\norm{(I_{\rm op}-\Pi)F'}_L^2$, where $\Pi=0$ for $m=0$.
For $m\ne0$ take $\Pi$ to be weighted orthogonal projection onto the span
of $p_{j_0},\ldots,p_{j_0+13}$. Although the projection is weighted, its range has
zero \emph{unweighted} coefficients above $j_0+13\le16$, so we may subtract their projection before
applying Lemma~\ref{lem:tail}. This subtraction substantially sharpens the bound.

\lead{Eliminating the additional moments}
Set $e=\eta$ and $\mathcal A=\eta I_{\rm op}$ for $t=0$.
For $t=1$ set $e=\eta-\delta$ and $\mathcal A=e I_{\rm op}+\delta\Pi$.
Let $B_I,B_J$ be the synthesis operators with columns $b_j$ for these sets.
Use $S_I=\diag(s_j:j\in I)$, and similarly $S_J$.
After subtraction of $\eta\norm{F'}_L^2$, the residual score is at most
\[
 a_I^* S_I a_I-\ip{\mathcal C F'}{F'}_L,\qquad
 \mathcal C=\mathcal A-B_J S_J B_J^* .
\]
Let $G$ have entries $\ip{e\mathcal A^{-1}b_j}{b_i}_L$.
It is $J^0$ except for $t=1$, $m\ne0$, where one subtracts
$(\delta/\eta)M_L^{-1}$ in the first $14\times14$ block,
$M_L=(\E Lp_i p_j)$ on that block. Indeed $e\mathcal A^{-1}
=I_{\rm op}-(\delta/\eta)\Pi$ and the unweighted $p_j$ are orthonormal.

Form the matrices
\begin{equation}
 M=e S_J^{-1}-G_{JJ},\qquad
 K=G_{II}+G_{IJ}M^{-1}G_{JI}. \label{eq:K}
\end{equation}
On the indices with $s_j>0$ the principal submatrix of $M$ is positive
definite, as checked by interval Cholesky factorization. Equivalently, even
subtracting just the positive terms keeps $\mathcal C$ coercive, by factoring
out $\mathcal A^{1/2}$ and comparing the squared singular values. The negative
terms can only increase $\mathcal C$. The positive block of $M$ is positive definite and its complementary
diagonal block, when present, is negative definite. Hence $M$ is
invertible by taking a Schur complement. The inverse update formula
\cite{HJ} gives
$K=e B_I^*\mathcal C^{-1} B_I$. Thus
\[
 \ip{\mathcal C F'}{F'}_L\ge e\,a_I^* K^{-1}a_I
\]
by minimum norm with prescribed moments $B_I^*F'=a_I$.
Interval Cholesky factorization also certifies $K\succ0$.
For the norm inequality one may explicitly subtract the minimizing vector
$e\mathcal C^{-1}B_I K^{-1}a_I$ and expand the nonnegative remainder.

\lead{Normalization and order}
Orthogonalize the low $b_j$ in increasing order, placing $j=1$ before $j=0$
in the block $(-1,1)$. If $P_I$ is this permutation and
$P_I J^0_{II} P_I^\top=C_I C_I^\top$ is the lower Cholesky factorization, use
$O=C_I^{-1}P_I$. The radial orthonormal functions are the entries of
$O(b_j)_{j\in I}$. Their block in $D_*$ is
\begin{equation}
 \frac1{1-\eta}\,O^{-\top}\big(S_I-e K^{-1}\big)O^{-1}.
 \label{eq:D}
\end{equation}
In fact their moments are $O a_I$ in the temporary space.
For the final basis multiply all the radial unit vectors, including the two
split-off directions, by $\sqrt B\,\ee^{\ii m\theta}\sigma^t$. This divides
their moments by $\sqrt B$. Adding the blocks proves \eqref{eq:major}.

There are $2(2+4+6+8)+2+2=44$ columns. The blocks are
initially sorted by increasing $m$, then $t$, with the split-off columns first
within their blocks. The following five are moved to the front, preserving the
order of the others. Their moments are
\begin{equation}
 w_1=A,\quad w_2=D,\quad w_3=\lambda_U U,\quad
 w_4=\lambda_V V,\quad w_5=0. \label{eq:first}
\end{equation}
The first two are the split-off columns. The next three are the first
orthogonalized columns of $(-1,1),(-2,1),(-1,0)$ respectively. The positive
factors $\lambda_U,\lambda_V$ are the respective first normalization factors
from $O$ (approximately $.562639$ and $.747997$).
The last zero is the pole alignment $\widehat h_{0,-1}=0$.

\subsection{From pointwise phase constraints to matrix tests}\label{sec:weights}
For a positive bounded function $W$ on $(x,\theta,\sigma)$, bounded away from
zero and satisfying $\int W\dd\nu=1$, define
\[
 G(W)_{ij}=\int\frac{\overline{\Phi_i}\Phi_j}{W}\dd\nu,\qquad
 Q(W)=G(W)^{-1}-D_* .
\]
The two signs can receive different weights. This uses the separate constraints
$|h+k|\le1$ and $|h-k|\le1$.
Minimum weighted norm with prescribed moments gives
\begin{equation}
 1-w^*D_* w\ \ge\ \int W|X|^2\dd\nu-w^*D_*w\ \ge\ w^*Q(W)w.
 \label{eq:weight}
\end{equation}
The second inequality is attained for the least-norm function in the span
of $\Phi_j/W$ if the moment constraints alone are imposed. Indeed its
coefficient vector solves $G(W)c=w$, so its squared weighted norm is
$w^*G(W)^{-1}w$.

Form the inverse of the full Gram matrix first. Only then delete row
and column five of $Q(W)$, which multiply a zero moment. Put
$I_0=\{1,2,3,4\}$, $I_1=\{6,\ldots,44\}$, and use subscripts $0,1$ for
these two blocks of $Q$. Define
\begin{equation}
 S(W)=\Lambda(Q_{00}-Q_{01}Q_{11}^{-1}Q_{10})\Lambda,\qquad
 \Lambda=\diag(1,1,\lambda_U,\lambda_V).
 \label{eq:SW}
\end{equation}
The condition $Q_{11}\succ0$ is checked at each use of this formula. With
$p=(1,R,u,v)^\top$ it follows that
\begin{equation}
 1-w^*D_*w\ge |A|^2 p^*S(W)p. \label{eq:cond}
\end{equation}
Consequently \eqref{eq:major} rules out a violation if for each $z\in\mathcal B$
we can exhibit one $W$ with $p^*S(W)p\ge0$. This is the reason for retaining only the five coordinates of
\eqref{eq:box}. The positive block has eliminated all 39 free complex
moments without imposing any bounds on them.

At $W=1$ the first two
rows and columns of $S(1)$ vanish, since both equality directions have
eigenvalue one and are uncoupled. The other diagonal entries are about
$-.317526$ and $-.168366$. These are the two angular obstructions to using
a single weight.

\subsection{Explicit weights away from equality}\label{sec:global}
The two remaining moments $U,V$ have angular frequencies $-1$ and $-2$.
This suggests choosing weights from a quadratic in $\zeta=\ee^{\ii\theta}$.
A squared modulus ensures positivity and gives a short exact recurrence
for the Fourier coefficients of its reciprocal.

\lead{Radial intervals and profiles}
Set $K=80$. On the interval $[x_{l-1},x_l]$, $1\le l\le K$, use
\[
 x_l=\sin\frac{\pi l^2}{2K^2},\qquad
 X_l=\sin\frac{\pi(2l-1)^2}{8K^2}.
\]
In the weight formulas only, write $X=X_l$, $Z=\sqrt{1-X^2}$.
The basis functions and the measure are integrated over the entire interval.
Values at shared endpoints are immaterial.
With $T_i$ the first-kind Chebyshev polynomials define
\[
 \binom{g}{h}=\frac1{200}
 \begin{pmatrix}26&194&90&36&14&2\\48&0&62&32&12&5\end{pmatrix}
 \big(T_i(2X-1)\big)_{i=0}^5
\]
where the last factor is a column. For a sign $\sigma$ and a real $r$ put
\[
 G_\sigma=\frac Z X(\sigma g+\ii r h),\qquad
 H_\sigma^{\rm ang}=Z^2\left(\sigma\frac{8+7X}{5}
                  +\ii r\frac{-15+12X+15X^3}{10}\right).
\]
The superscript distinguishes the second profile from the equality functions
$H_0,H_1$. The factor $Z/X$ permits rapid variation near the zero
of the first coordinate. These profiles define the weights exactly
on every interval. No smoothness assumption on an optimizing function
enters the construction.

\lead{The formula}
Use parameters $(\mu,\omega,r,\lambda,\kappa,\beta)$ with $\omega\in\C$ and
the others real. On each interval set
\begin{align*}
 U_*&=\mu(1+\beta Z^2)G_\sigma,& V_*&=\overline\omega H_\sigma^{\rm ang},\\
 P_*&=|U_*|^2+|V_*|^2,& D_{\rm ang}&=1+3P_*/2,\\
 a_*&=U_*/D_{\rm ang},& b_*&=V_*/D_{\rm ang}.
\end{align*}
Define
\begin{align}
 M_*&=\sqrt{1+3P_*}+\lambda(1-X)^3+\kappa\sigma(1-8X/5),\nonumber\\
 \widetilde W&=\frac{M_*\,|1+a_*\zeta+b_*\zeta^2|^2}
                   {1+P_*/D_{\rm ang}^2},\qquad
 W=\frac{\widetilde W}{\int\widetilde W\dd\nu}. \label{eq:wglobal}
\end{align}
Here $M_*\ge.6$ for all parameters below and
$|a_*|+|b_*|\le\sqrt{2P_*}/(1+3P_*/2)\le1/\sqrt3$. All these weights
are admissible. Their unnormalized angular means are $M_*$.

\lead{The complete list}
Let $\mathcal E=(1,-1,\ii,-\ii)$. Start with five weights with all parameters
zero except $\lambda=-.15,.25,-.40$ in turn, or $\kappa=-.10,-.40$ in turn.
For the following four types use $\kappa=0$. For each $\mu$ in a row take
$\omega=0$ and $\omega=\delta_* \mu e$ for each $e\in\mathcal E$.
\begin{center}
\small
\begin{tabular}{@{}ccll@{}}
\toprule
Type & $(r,\lambda,\beta)$ & $\delta_*$ & Values of $1000\mu$\\
\midrule
0 & $(1,0,0)$ & $.185$ & $4(27/20)^i$ for $0\le i\le15$, then $650$\\
1 & $(.7,-.15,.10)$ & $.18$ & $10,20,30,44,63,85,110,140,180$\\
2 & $(0,-.35,.20)$ & $.18$ & $65,100,130,166,220,350$\\
3 & $(0,.20,.15)$ & $.35$ & $600,900$\\
\bottomrule
\end{tabular}
\end{center}
Finally for $1000s=6,15,37,83,170,350,600$ in turn and each $e\in\mathcal E$,
take type 0 with $(\mu,\omega)=(s,.55se)$ and $(0,se)$, and, when $s\ge.08$,
also type 2 with $(\mu,\omega)=(s,.65se)$. This gives
$5+34\cdot5+7\cdot8+4\cdot4=247$ tests.

We use this order throughout. In each row take the listed amplitudes
in order, each time starting with $\omega=0$ and then following
$\mathcal E$. In the final group the order is $s$, then $e$, then
the displayed pairs.

\lead{Exact angular integrations}
Write $1/\widetilde W=\sum_{j\in\mathbb Z}c_j\zeta^j$ with
$c_{-j}=\overline{c_j}$. Define $d=(a_*-b_*\overline{a_*})/(1-|b_*|^2)$.
Then
\begin{align}
 c_0&=\frac{1+P_*/D_{\rm ang}^2}{M_*(1-|d|^2)(1-|b_*|^2)},\qquad
 c_1=-d c_0, \nonumber\\
 c_j&=-a_*c_{j-1}-b_*c_{j-2}\qquad(j\ge2). \label{eq:angular}
\end{align}
To see this, multiply the series by $1+a_*\zeta+b_*\zeta^2$.
The product has only nonpositive powers, since the quadratic has no
zeros in the closed disk. The coefficient at one gives
$c_1+a_*c_0+b_*\overline{c_1}=0$. The coefficient at zero gives
$c_0+a_*\overline{c_1}+b_*\overline{c_2}=(1+P_*/D_{\rm ang}^2)/M_*$.
Substitution yields \eqref{eq:angular}. In $G(W)_{ij}$ the angular factor
is $c_{m_i-m_j}\int\widetilde W\dd\nu$. Only $|m_i-m_j|\le7$ occur.

\begin{proposition}\label{prop:global}
For every $z\in\mathcal B$ outside the box
\begin{equation}
 \mathcal L=[0,.03]\times[.17,.26]\times[0,.004]\times[-.004,.004]^2
 \label{eq:local}
\end{equation}
one of the 247 weights gives $p^*S(W)p>0$.
\end{proposition}
\begin{proof}[Proof with finite checks]
For each weight, complex interval Cholesky factorization certifies
positivity of $Q_{11}$, and interval matrix operations enclose \eqref{eq:SW}. Details of
integration are in \S\ref{sec:verification}. With
$y_z=(1,z_1,\ldots,z_5)^\top$ and $F y_z=p$, let
$Q_{\R}=\Rea(F^*S(W)F)$. Round the upper triangle of $2^{42}Q_{\R}$ to nearest integers and reflect to give $T_0$, with error below $16$ in maximum absolute row sum. This error is explicitly
checked using balls, so
\[
 y_z^\top(T_0-16I)y_z\le 2^{42}p^*S(W)p .
\]
For a box with center column $b$ and half-width column $r$, augmented by
$b_0=1$, $r_0=0$, a sufficient test for the matrix $T_1=T_0-16I$ is
\[
 b^\top T_1 b>
 2\sum_i r_i |(T_1 b)_i|+\sum_{ij}|(T_1)_{ij}|r_i r_j .
\]
This follows by expanding the quadratic. Denote the left side by $V$
and the right side by $E=\sum_i E_i$, with
$E_i=r_i(2|(T_1 b)_i|+\sum_j|(T_1)_{ij}|r_j)$.

Here is the entire subdivision rule used for the finite check. Begin with
\eqref{eq:box} and all 247 tests. Assign a box contained in $\mathcal L$ to
the local argument. Otherwise scan the tests in the given order, stopping
at the first $V>E$ and accepting the box. If none succeeds, discard any
test with $V+E\le0$ for both children. Among the remaining tests choose
one maximizing $V/E$ and bisect along a coordinate maximizing $E_i$.
If the center is in $\mathcal L$, instead bisect along the coordinate
with the largest distance by which a face extends outside $\mathcal L$.
Break ties by first occurrence. Pass the retained tests to both
children in their original order and process the lower child first.

All comparisons after forming $T_1$ use integers, with endpoints in units
of $1/(1000\cdot2^{44})$. The following are the results of this enumeration,
with root depth zero. Every split has a remaining test and an exact midpoint.
\[
 \begin{array}{c|c|c|c}
 \text{nodes}&\text{positive leaves}&\text{leaves in }\mathcal L&
       \text{maximum depth}\\ \hline
 20\,559 & 10\,174 & 106 & 64
 \end{array}
\]
\end{proof}

\subsection{A uniform argument through equality}\label{sec:local}
The point $(u,v)=(0,0)$ is handled directly by $W=1$. For the rest of the
local box we need an estimate of second order in the distance from
$u=v=0$. The next lemma uses the convexity of an inverse quadratic
form to obtain such an estimate from just two endpoint calculations.

\begin{lemma}\label{lem:interp}
Let $W_\tau=1+\tau P_0$ with real, bounded $P_0$ of mean zero,
$\norm{P_0}_\infty<1$, and suppose $Q_{11}(W_{\pm1})\succ0$.
Put $S_\tau=S(W_\tau)$, $S'_0=\frac{\dd}{\dd\tau}S_\tau|_{\tau=0}$.
For $-1\le\tau\le1$,
\begin{equation}
 S_\tau\succeq S_0+\tau S'_0
       +\tau^2\left(\frac{S_1+S_{-1}}2-S_0\right)
       +\tau^3\left(\frac{S_1-S_{-1}}2-S'_0\right).
 \label{eq:interpolate}
\end{equation}
\end{lemma}
\begin{proof}
On $L^2(\nu)$ consider the affine quadratic form
$\int W_\tau|Y|^2\dd\nu-w(Y)^*D_* w(Y)$.
Prescribe the first four moments as $\Lambda p$ and the fifth as zero.
At either endpoint its restriction to the homogeneous constraint space
$\mathcal N$ is coercive. Indeed the least weighted norm for all 44
moments gives the positive block $Q_{11}$, and the remaining orthogonal
component costs its entire squared weighted norm. The least-norm lift is
a bounded map on the finite moment space. This proves coercivity in
$L^2(\nu)$ since the weights are bounded away from zero. By affinity
the same holds throughout the interval. The minimum on the affine space
is $p^*S_\tau p$ by successive minimization as in \eqref{eq:SW}.

Take the minimizer at zero as the origin on this affine space. Write
$C_\tau$ for the positive operator of the homogeneous form on $\mathcal N$.
The cross term with $Z\in\mathcal N$ is $2\tau\Rea\ip Z{Fp}$ for a fixed
linear map $F$, since it vanishes at zero. Completing the square gives
\[
 S_\tau=S_0+\tau S'_0-\tau^2 F^*C_\tau^{-1}F.
\]
For fixed $y$ the quadratic form of $C_\tau^{-1}$ is the supremum over $Z$
of $2\Rea\ip Zy-\ip{C_\tau Z}Z$, hence convex in $\tau$. Bounding it by
its endpoint chord proves \eqref{eq:interpolate}.
\end{proof}

\lead{Computing the derivative}
Let $Y$ be the $44\times4$ matrix sending $p$ to the moments of the minimizer
at zero. Its first four rows are $\Lambda$, the fifth is zero, and the remaining
rows are $-Q_{11}^{-1}Q_{10}\Lambda$ evaluated at $W=1$. Orthonormality gives
\[
 S'_0=Y^*\left(\int P_0\overline\Phi\Phi^\top\dd\nu\right)Y.
\]
The perturbations below have angular mean zero on each radial interval for
each sign separately. Consequently the leading $2\times2$ block of $S'_0$
is zero, because the two radial columns at zero have no other components.

\begin{proposition}\label{prop:local}
For every $z\in\mathcal L$ one has $p^* S(W)p\ge0$ for some admissible $W$.
\end{proposition}
\begin{proof}[Proof with finite checks]
Let $\epsilon=1/250$ and $\epsilon\tau=\max(u,|\Rea v|,|\Ima v|)$.
For $\tau>0$ put
\[
 (u,\Rea v,\Ima v)=\epsilon\tau (d_1,d_2,d_3).
\]
Here $0\le\tau\le1$, $d_1\ge0$, and the largest absolute coordinate of $d$
is one. Write $e_j$ for the coordinate vectors in $\R^3$.
The three rows of the table below use, respectively, the following
nine reference directions with $j=2,3$ and $\xi=\pm1$,
\[
 d^*=e_1,\qquad d^*=\xi e_j,\qquad d^*=e_1+.30\xi e_j .
\]
Use the profiles of \S\ref{sec:global} at $r=1$ and define
\[
 a'=\epsilon d^*_1 G_\sigma,\qquad
 b'=\epsilon(d^*_2-\ii d^*_3)H_\sigma^{\rm ang},\qquad
 P_0=\frac{2\Rea(a'\zeta+b'\zeta^2)}{\max(1,4(|a'|+|b'|))}.
\]
Thus $P_0$ has zero angular mean and $|P_0|\le1/2$. For the endpoint
matrices use the following polynomial majorants, valid by the geometric
series remainder,
\[
 \frac1{1\pm P_0}\le J_\pm=\sum_{i=0}^9(\mp P_0)^i+2P_0^{10}.
\]
Specifically, replace $G(1\pm P_0)$ by
$\bar G_\pm=\int J_\pm\overline\Phi\Phi^\top\dd\nu$. This increases
the Gram matrices in positive semidefinite order. Inversion reverses
this order, so the resulting $\bar Q_\pm$ are lower bounds on the exact
$Q$. We verify $(\bar Q_\pm)_{11}\succ0$. This also proves the endpoint
hypotheses of Lemma~\ref{lem:interp}. Minimization over the free moments
shows that the resulting $\bar S_\pm$ are lower bounds on $S_{\pm1}$.
Their coefficients in \eqref{eq:interpolate} are
$\tau^2(1\pm\tau)/2\ge0$. The needed angular integrals are now just
coefficients of Laurent polynomials.

Evaluate the right side of \eqref{eq:interpolate} with these lower bounds
on $p$ and divide by $\epsilon^2\tau^2$. The zeros proved above for
$S_0$ and $S'_0$ make the quotient a polynomial of degree at most three
in $\tau$ and at most two in each other real variable.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Fixed coordinate & Other two coordinates & Lower bound on coefficients\\
\midrule
$d_1=1$ & $|d_2|,|d_3|\le .16$ & $.0042$\\
$d_j=\xi$ & $0\le d_1\le1$, $|d_{5-j}|\le1$ & $.1640$\\
$d_1=1$ & $\xi d_j\in[a,b]$, $|d_{5-j}|\le b$ & $.0049$\\
\bottomrule
\end{tabular}
\end{center}
In the third row $[a,b]$ ranges over consecutive intervals with endpoints
$.16,.20,.30,.50,.75,1$. Choose $j$ attaining the larger of $|d_2|,|d_3|$.
These boxes cover all directions. The other coordinates range over
$0\le\Rea R\le.03$ and $.17\le\Ima R\le.26$ throughout.

The last column reports lower bounds on the tensor Bernstein coefficients
of the quotient \cite{Lorentz}. Here is the full conversion.
Write $C_0,\ldots,C_3$ for the four real symmetric coefficient matrices
of the right side of \eqref{eq:interpolate}, using $\bar S_\pm$
at the endpoints and the map $F$ of Section~\ref{sec:global} to pass
from a Hermitian matrix $S$ to $\Rea(F^*SF)$. Put
$y=(1,\Rea R,\Ima R,d_1,d_2,d_3)^\top$ and
$h_{ij}=\mathbf1_{i\le3}+\mathbf1_{j\le3}$ with indices starting at one.
After division, the Bernstein coefficient of index $\ell$ in $\tau$
is $y^\top T_\ell y$ with
\[
 (T_\ell)_{ij}=\epsilon^{-h_{ij}}
 \sum_{a=h_{ij}}^{\min(3,\ell+h_{ij})}
 (C_a)_{ij}\frac{\binom{\ell}{a-h_{ij}}}{\binom{3}{a-h_{ij}}}
 \qquad(0\le\ell\le3).
\]
For $a<h_{ij}$ we have $(C_a)_{ij}=0$ exactly. The first two rows
and columns of $S_0=S(1)$ vanish by \S\ref{sec:weights}, and the leading
$2\times2$ block of $S'_0$ vanishes by angular averaging.
The degree-three coefficients of
$\tau^k$ are $\binom{i}{k}/\binom{3}{k}$, $0\le i\le3$.
For any remaining variable $z$ on $[l,r]$ the degree-two coefficients
of $z$ and $z^2$ are $(l,(l+r)/2,r)$ and $(l^2,lr,r^2)$.
Multiplying entries for different variables gives all coefficients.
Reversing the endpoint order only reverses the coefficient list.
The Bernstein basis is nonnegative and sums to one. This proves positivity
for every $\tau>0$ and the case $\tau=0$ was proved directly.
\end{proof}

\subsection{Passage to finite matrices and nonattainment}\label{sec:conclude}
Propositions~\ref{prop:global} and \ref{prop:local} give a weight in
\eqref{eq:cond} for every potential violation. By \eqref{eq:major} and
$\norm X_\nu\le1$, this implies $\mathcal S\le B$, a contradiction.
The pair $H_0\pm\ii H_1$ with its common phase shows that
\[
 \norm{T}_{L^\infty\to L^1}=B .
\]
On the other hand the identity vector field $F(u)=u$ scores
$\sum_{\ell=1}^2\ip{TF_\ell}{F_\ell}=1$ because $d_0=1$.
To see explicitly why this suffices, approximate $F$ in $L^2$ by unit-valued
simple fields on finite partitions $(E_i)$ of the sphere. The matrices
$A_{ij}=\ip{T\mathbf 1_{E_i}}{\mathbf 1_{E_j}}$ have $Q_1(A)\le B$, and
the corresponding vector scores approach one by boundedness of $T$ on
$L^2$. For example, one can take partitions of vanishing mesh and
choose a representative point from each nonempty cell. The matrices
are nonzero for all sufficiently fine partitions since their vector
scores converge to one. Thus $\KG\ge1/B$. Together with \eqref{eq:B} this proves
\eqref{eq:answer}. We next describe the maximizers on the sphere and
then prove the finite strictness in Theorem~\ref{thm}.

\lead{Equality for the integral operator}
The range estimates in \S\ref{sec:params} still hold if $\mathcal S=B$,
by the strict numerical slack in them. Propositions~\ref{prop:global}
and \ref{prop:local}, including the strict bounds for $\tau>0$, force
$u=v=0$. Now take $W=1$. Equality in \eqref{eq:weight} and strict positivity
of $Q_{11}(1)$ force every free moment to vanish, since the first two
columns of $Q(1)$ vanish. Equality in the least-norm step puts $X$ in
the span of the first two columns, and $|X|=1$ almost everywhere.
Thus $h=\alpha H_0$, $k=\beta H_1$ with $|\alpha H_0\pm\beta H_1|=1$.
Adding and subtracting the squared equalities gives $|\alpha|=|\beta|=1$
and $\Rea(\alpha\overline\beta)=0$, since $H_0^2+H_1^2=1$ and
$H_0^2$ is nonconstant. Projection to the common-phase subspace did
not lose any part of either original function, as both projected norms
are already one in $L^2$. Up to a common phase, a unitary change of pole
and interchange, the rounding pair is therefore the only maximizing pair.

\begin{proposition}\label{prop:strict}
Every nonzero finite complex matrix $M$ satisfies $B Q_2(M)<Q_1(M)$.
\end{proposition}
\begin{proof}
This strictness uses only the rounding in Section~\ref{sec:round}. Suppose equality holds
for a maximizing vector strategy $(x_i,y_j)$. Write the rounding phases as
\[
 \psi_\pm(z)=\frac{z}{|z|}\ee^{\mp\ii\pi/4}
              \big(b(|z|)\pm\ii c|z|\big).
\]
Since their average score is already the scalar maximum, both assignments
of the signs attain that maximum for almost every pole $w$. 

Fix a row $i$, put $z=\ip{x_i}w$ and $z_j=\ip{y_j}w$.
Scalar optimality in this row alone requires
\[
 \overline{\psi_+(z)}\sum_j\overline{M_{ij}}\psi_-(z_j)
 \in[0,\infty)
\]
and the same with signs reversed. For this row the conditions
extend by continuity to every pole where $z$ and the relevant $z_j$
are nonzero, regardless of overlaps for other rows. Terms with $y_j=\lambda_j x_i$ sum
to $C\psi_-(z)$, where $C=\sum_{y_j\parallel x_i}\overline{M_{ij}}\lambda_j$.
Call the remaining sum $F(w)$.

Choose a unit $e\perp x_i$ and put
$w=\bar z x_i+\sqrt{1-|z|^2}\,e$. At $z=0$ all overlaps in $F$
are nonzero. Taking $z\to0$ along each argument $\phi$ gives
\[
 \ii C+\ee^{\ii\pi/4-\ii\phi}F(e)\in[0,\infty)
 \quad\text{for every }\phi.
\]
Thus $F(e)=0$ and $\ii C\ge0$. The reversed signs give $-\ii C\ge0$,
so $C=0$. Here and below a complex number declared nonnegative
is understood to lie on the nonnegative real axis.

Now take $z=t\ee^{\ii\phi}$ for real $-1<t<1$. Except for finitely many
angles $\phi$, no overlap occurring in $F$ vanishes anywhere along this
diameter. Indeed each nonparallel $y_j$ excludes at most two directions.
Then $D(t)=\ee^{\ii\pi/4-\ii\phi}F(w)$ is real analytic in $t$.
The row condition yields
\[
 \operatorname{sgn}(t)\sqrt{1-qt^2}\,\Ima D(t)-ct\,\Rea D(t)=0 .
\]
The two identities on the positive and negative half-intervals extend
separately to the entire interval by real analyticity. Adding and
subtracting gives $D\equiv0$. Up to a common rotation of the pole this
chart covers a full-measure set, so the row sum vanishes almost everywhere.
Doing this for every row forces the scalar maximum to be zero, impossible
for a nonzero matrix by the independent signs argument after
\eqref{eq:def}.
\end{proof}

\subsection{Strict separation from real planar rounding}\label{sec:strictreal}

By \eqref{eq:restriction} and Theorem~\ref{thm}, the ratio
$K_G(4\mapsto2)$ is at most $1/B$. In fact, for
$\epsilon=2\cdot10^{-6}$ we shall prove
\begin{equation}\label{eq:realimprove}
 K_G(4\mapsto2)=\sup_{0\ne M\ \mathrm{real}}\frac{Q^{\R}_4(M)}{Q^{\R}_2(M)}
 \le \frac1{B+\epsilon}<1.18655924<\KG.
\end{equation}
The real problem allows averaging over the full orthogonal group.
A matrix approaching $1/B$ would therefore give
a multiplier close to $d_j$ on \emph{all} harmonics of each fixed
degree $2j+1$. A variation of the rounding
phases using two additional frequencies rules this out.

\lead{Orthogonal averaging}
Suppose a real matrix $M$ satisfies $Q^{\R}_4(M)=1$ and
$Q^{\R}_2(M)\le B+\epsilon$. Fix optimal real vectors
$x_i,y_j\in S^3$ for the numerator.
Let $P_l$ denote
orthogonal projection onto all spherical harmonics of degree $l$ on
$S^3$. For an orthonormal real basis $Y_1,\ldots,Y_N$ of this space put
\[
 Z_l(x,y)=\frac{1}{N}\sum_{a=1}^N Y_a(x)Y_a(y).
\]
This kernel is invariant under simultaneous rotations and reflections,
and $Z_l(x,x)=1$ by integration. In particular it represents inner
products of unit vectors, with $Z_1(x,y)=x\cdot y$.

For normalized Haar measure on $O(4)$ we have the spherical addition identity
\cite{DaiXu,Schoenberg}
\begin{equation}\label{eq:rotaverage}
 \int f(Ux)\overline{g(Uy)}\,\dd U
 =\sum_{l\ge0} Z_l(x,y)\ip{P_l f}{P_l g}.
\end{equation}
Indeed, for a degree-$l$ harmonic $Y$ the average of $Y(Vy)$ over
$V$ fixing $x$ is $Y(x)Z_l(x,y)$. To see uniqueness, take $x$ as the
first axis. An invariant homogeneous polynomial of degree $l$ in
$(t,z)\in\R\times\R^3$ has terms $a_j t^{l-2j}|z|^{2j}$.
Harmonicity forces
$2(j+1)(2j+3)a_{j+1}=-(l-2j)(l-2j-1)a_j$,
so the value at $x$ determines it. Averaging $U$ first over $UV$
gives \eqref{eq:rotaverage} for spherical harmonics by orthogonality.
For completeness, restrictions of these harmonics span the restrictions
of all polynomials. On homogeneous polynomials give the monomials
$X^\alpha$ squared norms $\alpha!$ and make them orthogonal.
The Laplacian is then adjoint to multiplication by $|X|^2$, so
each homogeneous polynomial is the sum of a harmonic polynomial and
$|X|^2$ times one of degree two less. The summands of different
harmonic degrees on the sphere are orthogonal by the distinct
Laplacian eigenvalues $-l(l+2)$, obtained in polar coordinates.
Polynomial density and Cauchy--Schwarz give \eqref{eq:rotaverage}
for $f,g\in L^2$, with absolute convergence.

Write $\lambda_l=\sum_{ij}M_{ij}Z_l(x_i,y_j)$. Then
$\lambda_1=1$ and $|\lambda_l|\le\sinh(\pi/2)\,Q^{\R}_2(M)<2$.
In fact, for any real vector correlation $t$, the correlation of
the signs of two projections onto a common random direction is
$s=1-2\arccos(t)/\pi$. This follows by the angle between the two
vectors. Every power $s^k$ is a sign correlation by independent
repetitions. Substituting $t=\sin(\pi s/2)$ entrywise and summing
the absolute series gives the bound \cite{Groth,Pisier}, since
$Q_1^\R(M)\le Q_2^\R(M)$ and $.843\sinh(\pi/2)<2$.

Put $\mathcal T=\sum_l\lambda_lP_l$, a real self-adjoint operator
of norm at most two on $L^2$. For any two disk-valued
functions $f,g$ on $S^3$, the real part of their product with
conjugation is a planar inner product. The disk and circle give
the same matrix maximum by convexity. Summing \eqref{eq:rotaverage}
against the matrix entries gives
$\Rea\ip{\mathcal T f}g\le B+\epsilon$.

\lead{Approximate equality equations}
Write $F=\ee^{\ii\alpha}(H_0+\ii H_1)$ and
$G=\ee^{\ii\alpha}(H_0-\ii H_1)$. Since $\lambda_1=1$,
$\Rea\ip{\mathcal T F}G=2\E(ab)=B$.
The real multipliers and the $O(4)$-invariance of each harmonic space
imply that $\mathcal T$ commutes with complex conjugation and with
$O(4)$.
Independent rotations of the two coordinates give
$\mathcal T(\ee^{\ii\alpha}b)=\ee^{\ii\alpha}b_*(x)$.
Since $u\mapsto\bar u$ belongs to $O(4)$, the symmetry
$f(\bar u)=\overline{f(u)}$ of the input passes to the output.
Thus $b_*$ is real. Suppressing $\ee^{\ii\alpha}$, set
$E_0=\mathcal T b-a^2/b=b_*-a^2/b$.
Using $H_0+\ii H_1=\ee^{-\ii\pi/4}(b+\ii a)$ gives
\[
 \mathcal T F-LG=\ee^{\ii(\alpha-\pi/4)}E_0,\qquad
 \mathcal T G-LF=\ee^{\ii(\alpha+\pi/4)}E_0.
\]
Thus $Z=(\mathcal T F)\bar G=L+(a-\ii b)E_0$.
Taking the phase of $\mathcal T F$ as a response gives
$\E |Z|\le B+\epsilon$. For a real radial function $P$ of modulus
at most $13$ put $\tau=.004$ and
$\omega=\arcsin(a-\tau P)-\arcsin a$. Both arguments have modulus
less than one. Along the intervening segment $s$ we have
$|s^2-a^2|\le |s+a|\,13\tau\le26\tau$ and hence $1-s^2\ge b^2-26\tau>b^2/2$ since $b^2\ge1-q>.23$. Therefore
\[
 1-\cos\omega\le\omega^2/2\le\tau^2P^2/b^2,\qquad
 a\cos\omega+b\sin\omega=a-\tau P .
\]
Integrating $\Rea(\ee^{\ii\omega}Z)=L\cos\omega+(a-\tau P)E_0$
and comparing to $\E|Z|\le B+\epsilon$ and $\E\Rea Z=B$ gives
\begin{equation}\label{eq:realerror}
 \E(E_0P)\ge-\epsilon/\tau-\tau\E\big[L(P/b)^2\big].
\end{equation}
Taking the radial coefficients in \eqref{eq:mult} gives
\[
  \E(E_0p_{j0})=(\lambda_{2j+1}-d_j)\E(bp_{j0}).
\]
We will estimate the weighted sum of these errors in a single
application of \eqref{eq:realerror}.

\lead{A variation outside the common-phase subspace}
Set $y=x^2$ and choose
\[
 h(y)=1-5y+11y^2-8y^3,\quad W=(1-y)^{3/2}h(y),\quad
 \zeta=\ee^{3\ii\beta},\quad \xi=\ee^{\ii(2\alpha-3\beta)} .
\]
Under a common phase rotation the two frequencies acquire factors
$\ee^{3\ii\lambda}$ and $\ee^{-\ii\lambda}$, respectively. Neither
belongs to the subspace used in Section~\ref{sec:operator}.
The degree-four Bernstein coefficients of $h$ on $[0,1]$ are
$1,-1/4,1/3,3/4,-1$, so $|W|\le1$. The tangent vectors
\[
 f'=W(\zeta-F^2\bar\zeta),\qquad
 g'=-W(\zeta-G^2\bar\zeta)
\]
give purely imaginary ratios $f'/F,g'/G$ that are bounded.
For real $t$ let $S(t)$ be the real score under $\mathcal T$
of the phases $F\exp(tf'/F),G\exp(tg'/G)$. Then
\[
 \tfrac12 S''(0)=\Rea\ip{\mathcal T f'}{g'}-2\E\big[(L+aE_0)W^2\big].
\]
Indeed the second derivatives of the phases are $-F|f'|^2$ and
$-G|g'|^2$. Both $\Rea((\mathcal T F)\bar G)$ and
$\Rea((\mathcal T G)\bar F)$ equal $L+aE_0$, and each of $|f'|^2$ and
$|g'|^2$ has angular mean $2W^2$.
We also have
\[
 \frac{f'+g'}{2}=-\ii(2a^2-1)W\xi,\qquad
 \frac{f'-g'}{2}=W\zeta-2abW\xi .
\]
The absolute frequency pairs of $\zeta,\xi$ are $(0,3),(2,3)$.
For either pair $(r,s)$ let $p_j^{r,s}$ be the radial expression
in \eqref{eq:jac} with these $r,s$ and $i=j-(r+s-1)/2$, interpreted
as zero for $i<0$. The same Laplacian calculation and radial
orthogonality apply. Write
\[
 A_j=\E(Wp_j^{0,3}),\qquad C_j=\E((2a^2-1)Wp_j^{2,3}),\qquad
 D_j=\E(2abWp_j^{2,3}).
\]
Put $z_j=C_j^2-A_j^2-D_j^2$. By subtracting the energy of the
half-difference from that of the average,
$\Rea\ip{\mathcal T f'}{g'}=\sum_{j\ge1}\lambda_{2j+1}z_j$.
For the first sixty indices form the radial polynomial
\[
 P(x)=-2aW^2+\sum_{j=1}^{60}
       \frac{z_j p_{j0}(x)}{\E(bp_{j0})}=xR(x^2).
\]
Indeed $W^2$ is a polynomial in $y$ of degree nine, and $p_{j0}$
is $x$ times a polynomial of degree $j$ in $y$. Thus $\deg R\le60$.
Using the coefficient identity immediately following
\eqref{eq:realerror}, the second-order coefficient takes the form
\[
 \tfrac12 S''(0)=
 \sum_{j=1}^{60}d_jz_j-2\E(LW^2)+\E(E_0P)
   +\sum_{j>60}\lambda_{2j+1} z_j .
\]
We use the following finite inequalities.
\begin{align*}
 \sum_{j=1}^{60}d_jz_j-2\E(LW^2)&>.00349,\\
 2\E W^2-\sum_{j=1}^{60}(A_j^2+C_j^2+D_j^2)&<.000265,\\
 \sum_{j=1}^{60}\frac{\sqrt{2j+2}\,|z_j|}{|\E(bp_{j0})|}&<11,\qquad
 \E\big[L(P/b)^2\big]<.084 .
\end{align*}
By Parseval the second left-hand side bounds $\sum_{j>60}|z_j|$,
since $(2a^2-1)^2+(2ab)^2=1$. The sum of the squared moduli of
the basis elements in \eqref{eq:jac} for fixed $j$ is constant by
$U(2)$ invariance and equals $2j+2$ by integration. Hence
$|p_{j0}|\le\sqrt{2j+2}$, so $|P|\le2+11=13$.
Equation \eqref{eq:realerror} gives
$\E(E_0P)>-.00084$. Since $|\lambda_l|\le2$, it follows that
\[
 S''(0)/2>.00349-2\cdot.000265-.00084=.00212 .
\]
Every derivative of order $k$ of either phase has $L^2$ norm
$r_k=\big(\binom{2k}{k}\E W^{2k}\big)^{1/2}$ by angular integration.
For example $|f'/F|=2|W||\sin(3\beta-\arg F)|$, and
the mean of $(2\sin u)^{2k}$ is $\binom{2k}{k}$.
The product rule and $\norm{\mathcal T}_{2\to2}\le2$ give
\[
 \frac{|S^{(4)}(t)|}{24}\le
 \frac1{12}\sum_{k=0}^4\binom4k r_kr_{4-k}<.5 .
\]
Since $S(0)=B$, Taylor's formula at $t=\sqrt{.002}$ now gives
\[
 \frac{S(t)+S(-t)}2>B+t^2(.00212-.5t^2)>B+\epsilon .
\]
This contradicts the score bound and proves \eqref{eq:realimprove}.

\lead{Finite arithmetic for the real comparison}
For the coefficients, the tail and the fourth derivative estimate use
$\E y^k=1/(k+1)$ and $\E(y^{k+1/2}/b)=2\sqrt{1-q}\,I_{k+1}$
with $b=(1-qy)/b$ and the recurrence preceding \eqref{eq:rational}.
For $\E[L(P/b)^2]$ multiply the coefficient of $y^i$ in $R(y)^2$
by
\[
 2c\int_0^1\frac{x^{2i+4}}{b^3}\dd x
 =\frac{2c}q\Big((1-q)^{-1/2}-(2i+3)\sqrt{1-q}\,I_{i+1}\Big)
\]
and sum over $0\le i\le120$. This uses the derivative of
$x^{2i+3}/b$. These finite sums are evaluated as in Appendix~\ref{sec:verification}.

\subsection{Two lower bounds by a shifted projection}\label{sec:shift}

Bri\"et \cite[\S3.6]{BrietThesis} asked whether the Davie--Reeds
operator could improve the projection bound for dimension ratios
other than the unrestricted real constant. For $K_G(2d\mapsto2)$ the answer is
affirmative for every $d\ge2$. Here the shifted projection
\cite{Davie84,Reeds91} is used in Davie's spherical formulation. The extra step for planar responses is to
balance the two singular values of a real linear map into the plane.

Let $d\ge2$ and let $X$ be uniform on $S^{2d-1}\subset\R^{2d}$.
Let $P$ project in $L^2$ onto the span of the $2d$ real coordinate
functions, extended complex linearly. For $0<r<1$, put
\[
 s=\sqrt{X_1^2+X_2^2},\qquad p=\min(s/r,1),\qquad
 A=\E p^2,\quad b=\E(sp),\quad t=drb/2,\quad J=P-tI.
\]
The identity vector field scores $1-t$. For two planar responses,
written as complex phases $f,g$, put $h=(f+g)/2$, $k=(f-g)/2$.
Since $|h|^2+|k|^2=1$,
\begin{equation}\label{eq:shift0}
 \Rea\ip{Jf}{g}=\norm{Ph}_2^2-\norm{Pk}_2^2+t-2t\E|h|^2
 \le t+\norm{Ph}_2^2-2t\E|h|^2 .
\end{equation}
Write $u=|h|$. Take a unit vector in the range of $P$ in the
direction of $Ph$, arbitrary if $Ph=0$. It is of the form
$\sqrt{2d}\sum_\ell a_\ell X_\ell$ with $\sum_\ell|a_\ell|^2=1$.
The quadratic form $|\sum_\ell a_\ell X_\ell|^2$ has rank at most two
and trace one. Diagonalizing it by a real rotation gives
$\norm{Ph}_2\le\sqrt d\,\E(\eta u)$, where
$\eta^2=2\lambda X_1^2+2(1-\lambda)X_2^2$ for some $\lambda\in[0,1]$.

To balance the eigenvalues, linearize the square and then maximize
pointwise. This gives
\[
 d(\E\eta u)^2-2t\E u^2
 \le\sup_{z\ge0}\left\{-dz^2+\E H_z(\eta^2)\right\},\qquad
 H_z(v)=\max_{0\le w\le1}(2dz\sqrt v\,w-2tw^2).
\]
The maximum is attained at $w=\min(dz\sqrt v/(2t),1)$.
Thus $H_z$ is concave, joining a linear part and a square-root
part with equal slopes. Averaging over interchange of $X_1,X_2$
as in \cite{BBT} gives $\E H_z(\eta^2)\le\E H_z(s^2)$.
The optimizer is measurable, so taking the suprema over $z$ and the
function $w$ in either order reduces the problem to bounding
$d(\E sw)^2-2t\E w^2$ over $0\le w\le1$.
Cauchy--Schwarz with weight $sp$ yields
\[
 d(\E sw)^2-2t\E w^2
 \le\E[(dbs/p-2t)w^2]\le db^2-2tA .
\]
Indeed the coefficient vanishes at $s<r$ and is nonnegative otherwise,
where $p=1$. The last bound follows by substituting $w=p$.

The partition argument of Section~\ref{sec:conclude} applied to $J$
produces real matrices, since $J$ preserves real functions.
The score bound also holds for disk-valued simple functions by convexity
in each variable. Hence
\begin{equation}\label{eq:shift1}
 K_G(2d\mapsto2)\ge\frac{1-t}{t+db^2-2tA}.
\end{equation}
Normalizing a vector of $2d$ independent standard real Gaussians gives
the uniform law on the sphere. The sums of squares in successive pairs,
divided by two, are independent unit exponentials. Conditioning on
the sum of the last $d-1$ gives $\Pr(s>v)=(1-v^2)^{d-1}$ for
$0\le v\le1$. Integrating yields
\[
 A=\frac{1-(1-r^2)^d}{dr^2},\qquad
 b=rA+\int_r^1(1-v^2)^{d-1}\dd v.
\]
Choose $r$ by $2A-db^2=1$. The left side decreases from
$2-d(\E s)^2>1$ to $1/d$, since its derivative is
$(2drb-4)\E[s^2\mathbf1_{s<r}]/r^3$ and $rb\le\E s^2=1/d$.
The denominator in \eqref{eq:shift1} is then $(1-t)db^2$.
Since $p<1$ on $0<s<r$, one has $b<\E s$. Consequently
\[
 K_G(2d\mapsto2)\ge\frac{1}{db^2}>
 \frac{1}{d(\E s)^2}
 =\frac{4}{\pi d}\left(\frac{\Gamma(d+1/2)}{\Gamma(d)}\right)^2 .
\]
The last equality follows by integrating $\Pr(s>v)$ from zero to one.
The rightmost expression is the projection bound in
\cite[Theorem~1]{BBT}. It gives $9/8$ and $75/64$ for $d=2$ and $3$,
respectively. The polynomials and rational brackets for the shifted
bound in these two cases are as follows.
\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule
$d$ & $A$ & $b$ & Interval for $r$\\
\midrule
2 & $1-r^2/2$ & $(4-r^3)/6$ & $(.36385687882410,.36385687882411)$\\
3 & $1-r^2+r^4/3$ & $8/15-r^3/3+2r^5/15$ & $(.29954028632658,.29954028632659)$\\
\bottomrule
\end{tabular}
\end{center}
Substitution gives opposite signs of $2A-db^2-1$ at the endpoints.
Since $b$ decreases, the left endpoints suffice to give
$1/(db^2)>1.152594031$ and $1/(db^2)>1.210773642$, respectively.
Together with \eqref{eq:restriction} and \eqref{eq:realimprove} this
proves Theorem~\ref{thm:ratios}.

\section{Discussion}
The order-two complex constant is determined by the stationarity
equation of a one-parameter rounding. The matching construction has a
feature that distinguishes it from the CHSH example for $\KR(2)$.
Equality occurs on the sphere, and the two phases there are unique
up to the symmetries described in Section~\ref{sec:conclude}. Finite
partitions approach the value, but every finite matrix leaves a gap.

The formula has an arithmetic consequence. By the Hermite--Lindemann
theorem \cite{Lindemann}, $\KG$ is transcendental. Indeed, algebraicity
of $\KG$ would imply algebraicity of $q$ by \eqref{eq:answer}, and hence
of $0<\alpha=\arcsin\sqrt q$ by \eqref{eq:root}. This contradicts
$\exp(\ii\alpha)=\sqrt{1-q}+\ii\sqrt q$, since the exponential of a
nonzero algebraic number is transcendental. This observation is
independent of our direct proof of nonattainment.

Finally, the real and complex scalar problems differ even though both
allow planar phases. In the real problem the extra orthogonal symmetry
forces different angular components to share a multiplier. That
constraint yields the explicit gap in \eqref{eq:compfour}. The precise
value of the planar ratio remains open.

\section*{Use of AI tools}
The authors identified the problem. ChatGPT 6.3 Astra developed the
proof, wrote the verification routines, drafted the manuscript, and
revised it in response to the authors' feedback.

\section*{Acknowledgements}
We acknowledge support from the European Union through the
CHIST-ERA MoDIC project and from the Hungarian National Research,
Development and Innovation Office (NKFIH) under Grant
Nos.~2023-1.2.1-ERA\_NET-2023-00009 and K145927.

\appendix
\section{Verification of the finite inequalities}\label{sec:verification}
Sections~\ref{sec:operator}--\ref{sec:local} use interval and integer
arithmetic to certify the scalar norm. Section~\ref{sec:strictreal}
uses interval arithmetic to bound the effect of a real perturbation.
The checks in Section~\ref{sec:shift} require only rational substitution.

This appendix specifies the parameters and operations needed to
reproduce the checks. The \TeX{} source includes all 247 integer
matrices used in the subdivision, as described in
Section~\ref{sec:checklist}. The verification scripts are not included
in this version. We used the Arb routines in FLINT 3.6.0 via
python-flint 0.9.0. Runs under CPython 3.12.16 and 3.13.5 produced
identical logs.

\subsection{Enclosures and integration}
An interval represents a set containing the desired exact value.
A strict comparison requires disjoint enclosures in the stated
order. All intervals are computed by midpoint-radius arithmetic with
outward rounding \cite{Arb}, with a separate real interval for each
component of a complex number. Positivity requires a positive lower
endpoint. Starting with $[.75,.80]$, we bisect \eqref{eq:root} 590
times at 620-bit precision. At every step the sign is determined, and the final
endpoints are checked again. The resulting enclosures imply
\begin{align*}
 .76913619465909940617&<q<.76913619465909940618,\\
 .84277092670409401652&<B<.84277092670409401654 .
\end{align*}
The full intervals are used throughout, including in the division
giving the bounds in Theorem~\ref{thm}.

\lead{Radial arithmetic}
All checks on the multipliers and the finite reduction use Arb ball
arithmetic at 620-bit working precision. The weight integrals in
\S\ref{sec:majorant} reduce to even moments of $b$ and $1/b$.
For $J_l=\int_0^1 x^{2l}/b(x)\dd x$ and $M_l=\int_0^1 x^{2l}b(x)\dd x$,
integration by parts gives
\[
 J_0=\arcsin(c)/c,\qquad
 J_l=\frac{(2l-1)J_{l-1}-\sqrt{1-q}}{2lq},\qquad M_l=J_l-qJ_{l+1}.
\]
In particular $\E(p_i p_j/L)$ uses $2b(x)\dd x/c$, and
$\E(Lp_i p_j)$ uses $2cx^2\dd x/b(x)$. We form the polynomial
parts of \eqref{eq:jac} from
\[
 P_i^{(s,r)}(2y-1)=
 \sum_{l=0}^i (-1)^{i-l}\binom{i+r}{i-l}\binom{i+r+s+l}{l}y^l.
\]
Interval inverses and triangular factorizations use these Gram matrices.
For the 539 real pivots the least lower endpoint exceeds $.031$.
The 266 complex Hermitian tests at the next stage give
$266\cdot39=10\,374$ real diagonal residuals, all with lower endpoint
above $.185$.

\lead{Radial intervals without quadrature}
For \S\S\ref{sec:global}--\ref{sec:local} the remaining ball arithmetic
uses 200-bit precision. Write $z_x=\sqrt{1-x^2}$ and remove the angular
and sign factors from each basis column. Multiplication by $x$ cancels
the possible $1/x$ singularity. By \eqref{eq:jac} the resulting column
has the form
\[
 b(x) z_x^{s_i} f_i(x)+\alpha_i x^2 .
\]
Here $s_i=|m_i|$, $f_i$ is a polynomial with all exponents of parity
$1-s_i$ modulo two, and $\alpha_i=0$ unless $m_i=0$.
This includes the split-off terms because
$xH_t=(cx^2+(-1)^t xb(x))/\sqrt2$.

Integrate each product of two such columns against $2c\dd x/(B b(x))$.
There are three kinds of integrals.
\begin{itemize}
\item In $x^h z_x^s b(x)$ one has $h+s$ even. For even $s$ expand
$(1-x^2)^{s/2}$ and use $b=(1-qx^2)/b$. For odd $s$ also $h$ is odd.
Substitution $u=z_x$ gives the integrand
$-u^{s+1}(1-u^2)^{(h-1)/2}\sqrt{1-q+qu^2}$.
\item In $x^{h+2}z_x^s$ one has $h+s$ odd. For even $s$ this is a
polynomial. For odd $s$ write $z_x^s=(1-x^2)^{(s+1)/2}/z_x$.
\item The last integrand is $x^4/b(x)$. The interval mass uses
$2cx^2/(B b(x))$.
\end{itemize}
Thus, besides polynomials, it suffices to evaluate
$J_j(A,D;u)=\int_0^u t^{2j}\dd t/\sqrt{A+Dt^2}$. The formulas are
\begin{align*}
 J_0&=\begin{cases}
  \operatorname{arsinh}(u\sqrt{D/A})/\sqrt D & D>0,\\
  \arcsin(u\sqrt{-D/A})/\sqrt{-D} & D<0,
 \end{cases}\\
 2jD J_j&=u^{2j-1}\sqrt{A+Du^2}-(2j-1)A J_{j-1}.
\end{align*}
Use $J_j(1,-1;1)=\pi\binom{2j}{j}/(2\cdot4^j)$ at the singular endpoint.
Differences of these primitives give the exact radial entries.
Multiply by the angular coefficients already specified, average with
the factor $\sigma^{t_i+t_j}$ over the two signs and sum over intervals.
In particular, at unit weight this construction gives $G(1)=I$,
by orthonormality. We check that every computed entry encloses
the corresponding entry of the identity. For the local derivative
we use the exact identity.

\lead{Reducing all finite checks to arithmetic}
For completeness, even the elementary functions in this argument can be
enclosed using only rational operations and square roots. Write
\[
 F_s(v)=\sum_{k=0}^{259}\frac{s^kv^{2k+1}}{2k+1},\qquad s\in\{-1,1\}.
\]
For $|v|\le.42$ the absolute error in approximating $\int_0^v(1-st^2)^{-1}\dd t$
is at most $.42^{521}/(1-.42^2)<10^{-195}$.
Use two half-angle substitutions
\[
 u=\frac{x}{1+\sqrt{1+s x^2}},\qquad
 v=\frac{u}{1+\sqrt{1-s u^2}} .
\]
Then $4F_{-1}(v)$ encloses $\arcsin x$ after adding the stated error
multiplied by four, and $4F_1(v)$ gives $\operatorname{arsinh} x$ in the same
way, using the corresponding $s$ throughout. Also $\pi$ is eight times
$\arctan(\sqrt2-1)$. We check the range at each use.
For sine and cosine on $[0,1.58]$ take Taylor polynomials through degree
95 with error at most $1.58^{96}/96!<10^{-130}$. The endpoints
$(x,z_x)=(0,1),(1,0)$ are exact. These bounds suffice for every finite
calculation in the proof. Square roots of rational interval endpoints
can in turn be bounded by integer squaring.

\subsection{Checklist for independent verification}\label{sec:checklist}
The counts below refer to Theorem~\ref{thm} and its construction. The analytic
steps above apply to arbitrary measurable strategies. In particular no
net of strategies or approximation of the feasible set is required.

\begin{center}
\small
\begin{tabular}{@{}lrl@{}}
\toprule
Part & Count & What is checked\\
\midrule
Multipliers & $60$ & Signs and bounds in Lemma~\ref{lem:mult} by \eqref{eq:rational}\\
Harmonic blocks & $16$ & Positive pivots for $J^0_{II}$, $M_{++}$ and $K$\\
Radial intervals & $80$ & Primitives and the unit-weight identity\\
Residual blocks & $266$ & Positive pivots on the 39 free moments\\
Global weights & $247$ & Real lower forms with integer entries\\
Global subdivision & $20\,559$ & Complete binary tree of boxes\\
Local perturbations & $9$ & Two endpoints and one derivative each\\
Local coefficients & $8\,100$ & Strict lower bounds in \S\ref{sec:local}\\
\bottomrule
\end{tabular}
\end{center}
Here $M_{++}$ means the principal submatrix in \eqref{eq:K} on indices
where $s_j>0$. The 266 residual blocks consist of the unit weight,
247 global weights and 18 local endpoint lower bounds. For the local
polynomials there are $1+4+4\cdot5=25$ boxes. There are four nonconstant
spatial coordinates and the scale $\tau$ on each box, giving
$25\cdot3^4\cdot4=8100$ coefficients.

\lead{Order of the checks}
Compute the common matrix $D_*$ once. For each radial interval store the
integrals of the products of its 44 real radial columns. Group entries
by $(t_i+t_j\bmod 2,m_j-m_i)$ so each group uses a single angular
and sign factor per interval. For each test, sum the resulting entries
to obtain its Gram matrix. Invert this full matrix \emph{before} deleting
the zero moment in \eqref{eq:first}. This order matters because fixing
a moment to zero still constrains the minimizer.

To check positivity of a Hermitian matrix $A$, form lower triangular
entries in order from
\[
 R_{ij}=A_{ij}-\sum_{k<j} L_{ik}\overline{L_{jk}},\qquad
 L_{jj}=\sqrt{R_{jj}},\qquad L_{ij}=R_{ij}/L_{jj}\quad(i>j).
\]
Each real diagonal residual must have a positive lower bound. All divisions
and matrix solves must give finite enclosures. After the global integer
matrices have been formed, the subdivision in \S\ref{sec:global} uses only
integer additions, multiplications and comparisons. The recorded run made
$772\,442$ box--matrix comparisons, including discarded tests.

Specifically, $10\,174$ comparisons accept a box, $120\,668$ discard
a test, and $641\,600$ give neither decision. The equalities
$10\,174+106=10\,280$ and $2\cdot10\,280-1=20\,559$ account for
all leaves and nodes.

\lead{Intermediate values}
For example, the first weight has $\lambda=-.15$. Its integer matrix
$T_1$ is diagonal, with entries, in order,
\[
 \begin{array}{rrr}
  2\,727\,306\,736,&-70\,099\,607\,775,&-70\,099\,607\,775,\\
  -1\,482\,653\,364\,524,&-777\,490\,102\,841,&-777\,490\,102\,841 .
 \end{array}
\]
The complete numerical table follows the appendix in the source,
one comment line for each $T_1$, with the test index followed by the
21 upper triangular entries in row order. For an additional check
let $a_k$ be the concatenated entries, omitting the indices and
starting at $k=1$. Then
\begin{align*}
 \sum_{k=1}^{5187}a_k&=-611\,838\,720\,227\,485, &
 \sum_{k=1}^{5187}|a_k|&=798\,249\,442\,626\,735,\\
 \sum_{k=1}^{5187} k a_k&=-1\,564\,844\,244\,144\,846\,744 .
\end{align*}
The table allows the integer subdivision to be checked independently
of the construction of the forms. Its entries are outputs of the
interval calculation.

The following lower bounds on the local coefficients give
further checks on the direction and sign conventions. Each entry
in the last column takes the minimum bound over all five subintervals
of the mixed case.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
$\xi e_j$ & Direction $e_1$ & Direction $\xi e_j$ &
Direction $e_1+.30\xi e_j$\\
\midrule
$e_2$  & $.004253$ & $.164026$ & $.005606$\\
$-e_2$ & $.004253$ & $.164026$ & $.004943$\\
$e_3$  & $.004253$ & $.164026$ & $.005510$\\
$-e_3$ & $.004253$ & $.164026$ & $.005039$\\
\bottomrule
\end{tabular}
\end{center}

\lead{Real comparison}
At 620-bit precision the four sums in Section~\ref{sec:strictreal}
and the fourth derivative bound are enclosed as follows. Here $P$ is
the radial polynomial used in that section.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Enclosing interval\\
\midrule
$\sum_{j=1}^{60}d_jz_j-2\E(LW^2)$ & $(.00349239,.00349240)$\\
$2\E W^2-\sum_{j=1}^{60}(A_j^2+C_j^2+D_j^2)$ & $(.00026461,.00026462)$\\
$\sum_{j=1}^{60}\sqrt{2j+2}\,|z_j/\E(bp_{j0})|$ & $(10.67117,10.67118)$\\
$\E[L(P/b)^2]$ & $(.08374365,.08374366)$\\
$\sum_{k=0}^4\binom4k r_kr_{4-k}/12$ & $(.49358359,.49358360)$\\
\bottomrule
\end{tabular}
\end{center}
For example, the last interval uses powers of the polynomial
$(1-y)^3h(y)^2$ of orders zero through four and the exact integrals
of monomials on $[0,1]$. No sampling on the sphere is involved.

\begingroup\small
\pdfbookmark[1]{References}{biblio}

\endgroup
\end{document}